\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage[left=1in,right=1in,top=0.99in,bottom=0.86in,headheight=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage{aimr-frontmatter,tikz,booktabs}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newcommand{\PaperFullLeanAssuranceStatus}[1]{%
  \PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.} #1}}

\definecolor{ink}{RGB}{16,64,91}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,pdfauthor={Robert Barritz},pdftitle={Triangle density and spanning trees at finite orders}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}{Proposition}
\newtheorem{spectrallemma}{Spectral lemma}

\newcommand{\ind}{\mathbf 1}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\PaperTitle{Triangle density and spanning trees at finite orders}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{23 December 2026}
\begin{document}
\thispagestyle{plain}
\PaperTitleBlock
\begin{abstract}
For connected simple regular graphs of degree at least one million we determine the sharp upper boundary for the logarithmic spanning-tree deficit at each limiting triangle density. With bridges forbidden the boundary is a segment. In odd degree allowing bridges introduces a second segment. At sufficiently large fixed orders we locate a switch between two families of mixed rings in the bridgeless problem. For unrestricted odd degree we determine the least eventual periods of the normalized minimum at and between the two critical penalties.
\end{abstract}
\PaperFullLeanAssuranceStatus{The results are established within the finite simple graph model and the stated hypotheses: the sharp limiting boundary, stability, finite-order switch and profiles, least periods, and density estimate. All proof modules have been rebuilt with matching type and axiom reports. An AI reviewer reconstructed private Revision 3 and reported a separate complete Linux replay. The exact-switch supplement has also been checked. No qualified human mathematical examination is documented.}

\section{The upper boundary}

Alon \cite{Alon} investigated minimum spanning-tree counts in connected regular graphs. For orders close to multiples of twice the degree, \cite{Res} determines the two lowest counts and their graph types. For the limiting minimum of \(\tau(G)^{1/n}\), Kostochka \cite{Kos} proved \(2^{3/4}\) at degree three, and Sereni and Yilma \cite{SY} proved \(75^{1/5}\) at degree four, both equal to the corresponding \(K_{d+1}-e\) block rates. Here the variable is the triangle density as well as the degree and order. This paper extends the triangle penalty studied in \cite{Tri} to its sharp supporting lines, quantifies stability, and identifies how the finite-order minima change with the penalty. Constantine, Ganesh and Magda \cite[Corollary~3.3]{CGM} also bound spanning-tree counts using triangles, under a trace condition on the complementary Laplacian. That condition fails for \(K_{d,d}\) at large degree: its complement has \(2(d-1)\) nonzero Laplacian eigenvalues equal to \(d\), so the trace of the cube exceeds \((2d)^3\) once \(d>5\). Chen et al.\ \cite{Chen} solve the triangle-maximization problem for regular graphs allowing disconnected components, and van der Hoorn et al.\ \cite{HLM} study typical structure among regular graphs rich in triangles. Here we study deterministic connected graphs, optimizing tree counts jointly with the triangle density. The main mechanism is to split a graph into pieces of large internal edge connectivity. The difficult step is to show that only a few small block types can have zero cost on the relevant supporting lines. Throughout, \(G\) is a finite connected simple undirected \(d\)-regular graph of order \(n\), with integer \(d\ge10^6\). Count spanning trees \(\tau\) as edge sets and triangles \(H\) as unordered triples. With natural logarithms, put
\[
 L=\log d,\qquad \rho=\frac{6H(G)}{nd^2},\qquad
 D=d\left(L-\frac{\log\tau(G)}n\right).
\]
At a fixed order, a larger \(D\) means fewer trees. For a piece \(X\), keep \(d\) fixed even if its degrees are smaller and set
\[
 \beta_X=|V(X)|/d,\quad W_X=6H(X)/d^3,\quad C_X=|V(X)|L-\log\tau(X).
\]
Thus \(W_G=\beta_G\rho\) and \(C_G=\beta_G D\).

A \emph{port} is a vertex missing one unit of degree. Our two-port pieces are
\[
 P=K_{d,d}-e,\qquad A=K_{d+1}-e .
\]
Use their names also for the points \((r_X,D_X)=(W_X,C_X)/\beta_X\). In odd degree let \(F\) be the complement on \(d+2\) vertices of a three-vertex path and \((d-1)/2\) disjoint edges on the other vertices. It has one port. An internal vertex on a path can carry \(d-2\) such pieces as leaves. The resulting point is
\[
 J=(r_J,D_J)=\frac{(W_F,\ C_F+L/(d-2))}{\beta_F+1/[d(d-2)]}.
\]

\noindent
Write \(\ell_{XY}(r)=a_{XY}+b_{XY}r\) for the line through \(X,Y\).
\begin{theorem}\label{th:env}
For every such graph,
\[
 D<
 \begin{cases}
 \ell_{PA}(\rho)&\text{if \(d\) is even or bridges are forbidden},\\
 \min\{\ell_{PJ}(\rho),\ell_{JA}(\rho)\}&\text{for unrestricted odd \(d\)}.
 \end{cases}
\]
For each fixed \(d\), the possible limits of \(\rho\) as \(n\to\infty\) form \([0,r_A]\).
At each such limit the indicated right side is the largest possible limiting \(D\) in the specified class.
In odd degree \(0<r_J<r_A\) and \(J\) lies strictly above the segment \(PA\).
\end{theorem}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[->] (0,0)--(5.7,0) node[right] {\(\rho\)};
\draw[->] (0,0)--(0,2.95) node[above] {\(D\)};
\draw[dashed,thick] (0,.46)--(5,2.54);
\draw[ink,very thick] (0,.46)--(3.45,2.32)--(5,2.54);
\draw[densely dotted] (3.45,2.32)--(3.45,0) node[below]{\(r_J\)};
\draw[densely dotted] (5,2.54)--(5,0) node[below]{\(r_A\)};
\foreach \x/\y/\lab in {0/.46/P,3.45/2.32/J,5/2.54/A}
 {\fill (\x,\y) circle(1.5pt) node[above left]{\(\lab\)};}
\draw[ink,very thick] (6.45,1.95)--(7.24,1.95) node[right,black] {Odd, bridges allowed};
\draw[dashed,thick] (6.45,1.30)--(7.24,1.30) node[right] {Even or bridgeless};
\end{tikzpicture}

\small Schematic, with the gap exaggerated. The extra point comes from branching.
\end{center}

\paragraph{The penalty problem.}
At a fixed order minimize
\[
 T_\sigma(G)=\tau(G)e^{\sigma W_G},\qquad \sigma\ge0.
\]
For a line \(a+b\rho\) define the normalized count
\begin{equation}\label{eq:Z}
 Z_{a,b}(X)=\exp(a\beta_X+bW_X-C_X).
\end{equation}
Use value zero for disconnected graphs. Theorem~\ref{th:env} implies that the smallest \(\sigma\) for which \(T_\sigma(G)>\exp(n(L-D_P/d))\) at every order is \(b_{PA}\) in the bridgeless class and \(b_{PJ}\) in unrestricted odd degree. Indeed the lines through \(P\) suffice, while any smaller slope fails on a sequence approaching the other end of the corresponding segment. The constant in \cite{Tri}, \(L-1\), exceeds both slopes.

For bridgeless graphs the large-order switch takes place slightly \emph{below} \(b_{PA}\). Theorem~\ref{th:switch} gives its exact displacement. In odd degree with bridges allowed, Theorem~\ref{th:odd} instead gives a whole interval with an eventual period arising from \(J\). We prove the boundaries by local estimates in Sections~\ref{sec:coeff}--\ref{sec:sharp}. The finite conclusions use the positive gap left on every other type of piece.

\section{Coefficients and the cost of a piece}\label{sec:coeff}

Here are the numerical margins needed for the three lines. Take \(t=1/d\) and
\(w=1-7t^2+6t^3\). Edge transitivity and the matrix-tree theorem, and for \(F\) the complement calculation in \cite[Section~4]{Deg}, give
\[
\begin{aligned}
 \tau(P)&=d^{2d-4}(d-1)^2,& \tau(A)&=(d+1)^{d-2}(d-1),\\
 \tau(F)&=(d+2)^{(d-3)/2}(d^2-1)d^{(d-1)/2},&
 W_A&=W_F=w .
\end{aligned}
\]
For \(A\) one edge deletion destroys \(d-1\) triangles. For \(F\) each of the \((d+3)/2\) missing edges destroys \(d\) triangles of the complete graph, with one double count. Also \(W_P=0\).

Write \([M]\) for a fresh error of absolute value at most \(M\). We have \(L>13.8\) and \(Lt<0.000014\) by \cite[Section~2]{Tri}. For \(0\le x\le1/2\), integration gives
\[
 0\le\log(1+x)-x+x^2/2\le x^3/3,\qquad
 0\le-\log(1-x)-x\le x^2.
\]
Consequently
\begin{align*}
 D_P &=L-\log(1-t)=L+t+[t^2],\\
 C_A &=2L-(1/t-2)\log(1+t)-\log(1-t)=2L-1+7t/2+[3t^2],\\
 C_F &=2L-\tfrac{1-3t}{2t}\log(1+2t)-\log(1-t^2)=2L-1+4t+[7t^2].
\end{align*}
Dividing by \(1+t\) for \(A\) and by \(1+2t+t^2/(1-2t)\) for \(J\), after adding \(Lt/(1-2t)\) to \(C_F\), gives
\begin{align*}
 D_A&=2L-1+(9/2-2L)t+[20Lt^2],& r_A&=1-t+[20t^2],\\
 D_J&=2L-1+(6-3L)t+[20Lt^2],& r_J&=1-2t+[20t^2].
\end{align*}
For example, multiplying the linear approximation to \(D_J\) by its denominator leaves error at most \((7+3L+6L+4L)t^2\), since \(1/(1-2t)<1.5\). For \(D_A\) the bound is \((3+2L)t^2\), and for each density at most \(13t^2\).

In particular \(r_J>1/2\) and \(r_A-r_J>t/2\). For \(X=A,J\) respectively, take \(\kappa_X=5/2,3\). Then
\[
 b_{PX}=L-1+(\kappa_X-L)t+[100Lt^2],\qquad b_{JA}=L-3/2+[160Lt].
\]
Multiplying the proposed main term by \(r_X\) leaves an error at most \((42L+1)t^2\) against \(D_X-D_P\). For \(JA\) compare \((L-3/2)(r_A-r_J)\) with \(D_A-D_J\), losing at most \(80Lt^2\). Thus \(b_{PJ}-b_{PA}\ge(1/2-200Lt)t>0\), and
\[
 L-2<b_{JA}<b_{PA}<b_{PJ}<L-1 .
\]
The terms involving \(J\) are used only in odd degree. In particular \(J\) is above \(PA\).
For any applicable line write \(a,b\) for intercept and slope. Since \(a_{JA}=D_P+(b_{PJ}-b_{JA})r_J\), we have \(D_P\le a\le L+1\). Also
\begin{equation}\label{eq:lines}
 0<2L-1-a-b\le L/d.
\end{equation}
Indeed \(a+b=2L-1+(c-L)t+[200Lt^2]\) with \(c=7/2,4,3\) for \(PA,PJ,JA\) respectively. On the first two lines add \(D_P\) to their slopes. On \(JA\) use \(D_A+b_{JA}(1-r_A)\), with error bounds \(20Lt^2,160Lt^2,20Lt^2\) from \(D_A\), the slope error times \(t\), and the density error times the slope.

\subsection{Cutting and lifting}

Split induced pieces repeatedly across cuts with fewer than \(z=7d/16\) edges. Stop at singletons or pieces whose nontrivial cuts all have at least \(z\) edges; call these the \emph{terminal pieces}. Contract pieces to the connected loopless multigraph \(Q\), retaining parallel edges. Put
\[
 q=|E(Q)|-|V(Q)|+1,\quad \eta=\frac{\log z}{z-1},\quad
 u=\frac{L-a/d}{d-2},\quad \zeta=\eta-2u .
\]
We have \(L\le du=L+(2L-a)/(d-2)\le L+0.01\) and \(d\eta>(16/7)(L-0.827)>2du\).
For a piece \(X\) let \(s=|V(X)|,\ k=ds-2|E(X)|\), its external degree. Put
\[
 g_X=\log Z_{a,b}(X)+u(k-2)\ind_{\{k>0\}} .
\]
Singletons have zero gap. A one-port piece would have a bridge, so we never need the \(PA\) estimate for \(k=1\).

Every induced subgraph of \(Q\) on at least two vertices has a cut of size at most \(z\), by the first split separating its vertices. Hence \(\log\tau(Q)\ge\eta q\) by \cite[Lemma~4]{Deg}. Lift a tree of \(Q\) with internal trees. Since \(b>0\) and \(\sum_X(k-2)=2q-2\), for a nontrivial quotient we get
\begin{equation}\label{eq:lift}
 \log Z_{a,b}(G)\ge\sum_X g_X+\log\tau(Q)-2u(q-1)
 \ge\sum_Xg_X+2u+\zeta q .
\end{equation}
For one piece the log value equals its gap.

\section{The local comparison}\label{sec:local}

We first record the spectral estimate used to keep the list of possible tight pieces finite. The clipping argument is that of \cite[Lemma~5]{Deg}; the scalar bounds are from \cite[Section~2.1]{Tri}. The relevant parts of those originally private companion manuscripts have been formally checked as dependencies of this paper, and their exact text is included in the support.

\begin{spectrallemma}\label{lem:tail}
Let \(X\) be a terminal nonsingleton with internal maximum degree at most \(d\), order \(s\), and normalized adjacency eigenvalues \(1=x_1>x_2\ge\cdots\ge x_s\ge-1\). Put \(\beta=s/d\), \(L=\log d\), and
\[
 f(x)=-\log(1-x)-x,\quad p(x)=Lx^2+(L-1)x^3-f(x),\quad
 R=\sum_{i\ge2}p(x_i)-\log\beta .
\]
Assume \(d\ge10^6\) and put \(B=\beta\sqrt{210e^4/d}\). If \(B>1\), then \(R>0.10\beta\).
If \(B\le1\), let \(r\) count nonprincipal eigenvalues at most \(-3/4\), let \(\Delta=\sum_{x_i\le-3/4}(1+x_i)\), and let \(y\) sum the squares of the remaining nonprincipal eigenvalues. Then
\[
 R\ge r\log2-\log(1+r)+y+0.06L\Delta .
\]
\end{spectrallemma}
\begin{proof}
The trace \(T=\sum x_i^2\) satisfies \(\beta\le T\le s/z\): write it as the sum of \(1/(a_i a_j)\) over ordered internal edges and use \(z\le a_i\le d\). On \([-1,-3/4]\), \(p(-1)=\log2\) and \(p'(x)\ge (L/3-3)x^2\ge0.06L\). On \([-3/4,1)\),
\[
 p(x)\ge2x^2-\left[\log\frac{e^4}{d^2(1-x)}\right]_+ ,
 \qquad [v]_+=\max(v,0).
\]
Indeed \(f(x)/x^2=\int_0^1 t/(1-tx)\,dt\), extended at zero, is convex. Thus \(p(x)/x^2\) is concave, and it exceeds two at both \(-3/4\) and \(c=1-e^4/d^2\): at the first endpoint \(f(x)/x^2\le1\), so \(p(x)/x^2\ge L/4-1/4>2\). At the latter endpoint and beyond, the identity
\[
 p(x)=\log(d^2(1-x))-(2-x^2-x^3)L+x-x^3
\]
gives \(p(x)\ge\log(d^2(1-x))-5Le^4/d^2\), which is greater than two at \(c\), since \(5Le^4/d^2<2\), and verifies the desired inequality for \(x\ge c\).

For \(x_j>c\) with \(j\ge2\), the trace bound gives \(jc^2\le T\le s/z\), so \(j/s\le1.01/z\).
The Euclidean projector onto the span of right walk eigenfunctions \(2,\ldots,j\) has a diagonal entry at least \((j-1)/s\). Normalizing its corresponding projected coordinate vector gives a weighted-mean-zero function of Euclidean norm one with maximum absolute coordinate \(M_0\), where \(M_0^2\ge(j-1)/s\). Its edge energy is at most \(d(1-x_j)\). The rank-clipping estimate in \cite[Lemma~5]{Deg} gives a lower bound
\[
 \frac{zM_0^4}{4(2M_0^2+8/z)}
 \ \ge\ \frac{z^2(j-1)^2}{40.08s^2}.
\]
Consequently \(1-x_j\ge d(j-1)^2/(210s^2)\) since \(40.08(16/7)^2<210\). This uses the triangle cutoff \(c\), with \(jc^2\le T\) supplying precisely the needed rank bound.

Each positive scalar loss is now at most \(2[\log(B/(j-1))]_+\). For \(B>1\) the decreasing-function integral bound
\(\sum_{i\ge1}[\log(B/i)]_+\le \log B+\int_1^B\log(B/t)\,dt=B-1\)
applies; for \(B\le1\) the sum vanishes. In the first case \(B<0.108\beta\), \(T\ge\beta\), and the pointwise bounds give
\[
 R\ge(\beta-1)\log2-0.216\beta+2-\log\beta>0.10\beta ,
\]
using \(\log2>0.69\) and \(\log\beta\le0.37\beta\). In the second case \(\beta\le1+r+y\); summing the two pointwise bounds and using \(\log(1+r+y)\le\log(1+r)+y\) proves the assertion.
\end{proof}

\begin{lemma}\label{lem:gap}
On \(PA\) assume \(k\ne1\). For every applicable line, each terminal nonsingleton has positive gap except for the following pieces, which have gap zero.
\[
\begin{array}{c|ccc}
\text{Line}& PA&PJ&JA\\ \hline
\text{Zero gap}&P,A&P,F&F,A
\end{array}
\]
At fixed \(d\) every positive gap is at least \(\epsilon_d s\) for some \(\epsilon_d>0\).
\end{lemma}

\begin{proof}
We detail the transfer of the spectral estimates from \cite{Tri}. The new slopes introduce a potential loss proportional to \(W=W_X\), and zero external degree must be considered. Suppress the subscript \(X\). Let \(a_i\) denote internal degrees, \(M=\operatorname{diag}(a_i)\), \(V=\sum a_i\), and \(S=M^{-1/2}A_XM^{-1/2}\) for the internal adjacency matrix \(A_X\). Order the eigenvalues as \(1=x_1>x_2\ge\cdots\ge x_s\ge-1\). Put
\[
 f(x)=-\log(1-x)-x,\quad p(x)=Lx^2+(L-1)x^3-f(x),\quad
 R=\sum_{i\ge2}p(x_i)-\log\beta .
\]
Equations (4)--(5) of \cite{Tri} give
\begin{align}
 \beta&\le\operatorname{tr}S^2\le\beta+\frac{16k}{7d^2},\qquad W\le U=\operatorname{tr}S^3,\label{eq:trace}\\
 C&=\sum_i\log(d/a_i)+\log V-1+\sum_{i\ge2}f(x_i)
 \le L\beta+(L-1)W+1.5k/d-R . \label{eq:det}
\end{align}
These estimates use only the cut and degree conditions. The polynomial \(p\) stays fixed as the line changes. In particular the size correction \(-\log\beta\) remains in \(R\).

Suppose \(g_X\le0\). As \(0\le W\le\beta\), the change of coefficients satisfies
\[
 (a-L)\beta+(b-L+1)W=(a-L)(\beta-W)-(2L-1-a-b)W\ge-LW/d
\]
by \eqref{eq:lines}. With \(\chi=\ind_{\{k>0\}}\), the bounds on \(du\) give
\begin{equation}\label{eq:budget}
 R+0.89 Lk/d\le (W+2.002\chi)L/d .
\end{equation}

\paragraph{Two passes over the spectrum.} The argument excludes the large-budget case, reduces the small-budget case to at most one exceptional eigenvalue, and then uses size, deficit and parity to isolate the possible pieces. A strict nonbipartite comparison completes the one-exceptional-eigenvalue case.
For \(B=\beta\sqrt{210e^4/d}<0.108\beta\), Spectral Lemma~\ref{lem:tail} gives \(R>0.10\beta\) if \(B>1\). That case contradicts \eqref{eq:budget} since \(\beta>9\). In fact it gives \(g_X>0.09\beta\) without the supposition \(g_X\le0\). For \(B\le1\) let \(r\) count nonprincipal eigenvalues at most \(-3/4\), let \(\Delta\) sum \(1+x_i\) over those, and let \(y\) sum the squares of all other nonprincipal eigenvalues. By \eqref{eq:trace} and Spectral Lemma~\ref{lem:tail},
\[
 \beta\le1+r+y,\qquad R\ge r\log2-\log(1+r)+y+0.06L\Delta .
\]
For \(r\ge2\) the first difference is at least \(0.12r\), by \(\log(4/3)>1/4\) at two and increments at least \(\log2-1/3\). This contradicts \eqref{eq:budget}. Thus \(r\le1\), and
\[
 y\le(4.002+y)L/d<0.0000562,\qquad
 \sqrt y<0.0075,\qquad \Delta<67/d .
\]
For clarity the first numerical bound follows by solving for \(y\) with \(L/d<0.000014\). The eigenvalues counted in \(y\) now satisfy \(p(x)\ge(0.992L-1)x^2\) since \(f(x)\le x^2\). On the exceptional interval \([-1,-1+\Delta]\), we have \(p(-1)=\log 2\) and \(p'(x)\ge0.999L-3\), using \(2x+3x^2\ge1-4\Delta\). Subtract \(\log\beta\le\log(1+r)+y\). Since \(r=0\) or \(1\), we obtain \(R\ge0.78L(y+\Delta)\) and
\begin{equation}\label{eq:int}
 0.78d(y+\Delta)+0.89k\le W+2.002\chi .
\end{equation}

The checked refined charge estimate is \texttt{refinedCharge} in \nolinkurl{S1LineModes.lean}; the theorem map gives its exact location.

\paragraph{No exceptional eigenvalue.}
For \(r=0\), \(W\le1+y<1.001\), so \(k\le3\). Simplicity gives \(k\ge s(d+1-s)\), while \(s>z\). Therefore \(m=s-d\ge1\), and \(m\le dy\) by \eqref{eq:trace}. If \(k=0\), then \(m=1\). Otherwise \eqref{eq:int} gives \(m+k\le3\). Since \(ds-k\) is even, the pairs \((m,k)\) are
\[
 (1,0),\quad (1,2),\quad (2,1).
\]
The first is the clique, with strictly smaller \(C\) and more triangles than \(A\). The second is \(A\), tight on its incident lines and strictly below \(PJ\). The third has odd \(d\) and complement degrees \(2,1,\ldots,1\), forcing \(F\). On either line through \(J\) its definition gives \(C_F=a\beta_F+bW_F-u\). The excluded line \(PA\) would give a negative gap here.

\paragraph{One exceptional eigenvalue.}
For \(r=1\) write that eigenvalue as \(-1+\delta\), where \(\delta=\Delta\). The remaining nonprincipal cubes have absolute sum at most \(y^{3/2}\), so \(W\le U\le3\delta+y^{3/2}<0.001\). By \eqref{eq:int}, \(k\le2\) and
\[
 d(y+\delta)<
 \begin{cases}
 0.0013&k=0,\\
 1.43&k=1,\\
 0.29&k=2 .
 \end{cases}
\]
Thus \(\sqrt y<0.0012\). With \(m=s-2d\), equation \eqref{eq:trace} gives
\begin{equation}\label{eq:ex}
 y=m/d+2\delta-\delta^2+E,\qquad 0\le E\le (16/7)k/d^2 .
\end{equation}
For \(m<0\) use a Euclidean unit vector \(v\) with \(A_Xv=(-1+\delta)Mv\). Then \(v_i^2\le 1/((1-\delta)^2(d-2))<1.25/d\) by Cauchy--Schwarz. Writing \(L_{\overline X}\) for the complement Laplacian, we have
\[
 M+A_X=\mathbf1\mathbf1^\top+\operatorname{diag}(2a_i-s)+L_{\overline X}.
\]
This implies \(d\delta\ge-m-5/d\) since \(\sum_i(d-a_i)=k\le2\). Now \eqref{eq:ex} gives \(d(y+\delta)>1.99\), impossible. For \(m\ge0\), parity and \eqref{eq:ex} leave \((m,k)=(1,1),(0,0),(0,2)\).

Normalize an eigenvector for \(-1+\delta\) by \(v^\top Mv=1\). With \(\mu=\sum a_i|v_i|/V\), the ordinary edge energy of \(|v|\) is at most the signless energy \(\delta\) of \(v\). Thus
\[
 \sum_i a_i(|v_i|-\mu)^2\le\delta/(1-x_2)\le1.01\delta,
 \qquad \mu^2\ge(1-1.01\delta)/V>0.499/d^2
\]
using \(s\le2d+1\). Assign zeros either sign. For the \(e_0\) edges whose ends have equal signs, sum
\[
 (|v_i|+|v_j|)^2\ge 2\mu^2-2\big((|v_i|-\mu)^2+(|v_j|-\mu)^2\big)
\]
to obtain \(3.02\delta\ge2e_0\mu^2\). When \(m=1\), the larger class has degree sum at least \(d(d+1)-1\), with at most \(d^2\) crossing edges. Hence \(2e_0\ge d-1\), giving \(d\delta>0.16\), contrary to \(1+2.99d\delta\le d(y+\delta)<1.43\).

At \(m=0\), a bipartite piece with \(d^2-k/2\) edges needs at least \(d\) vertices per shore. This gives \(K_{d,d}\) or \(P\), with the former strictly below \(P\). Otherwise \(e_0\ge1\). This is the decisive case: the triangles forced by the nonbipartite piece pay for its loss of spanning trees. We have \(\delta>0.32/d^2\) and \(y<17\delta\) by \eqref{eq:ex}. Converting the normalized triangle sum term by term gives
\[
 W\ge(1-2/d)^3U\ge(1-2/d)^3(3\delta-3\delta^2-y^{3/2})>2.8\delta .
\]
Now use the exact identity in \eqref{eq:det}. The degree term is at most \(-\log(1-2/d)\le2/d+2.01/d^2\) by multiplying the factors \(a_i/d\). Also \(V\le2d^2\), \(f(-1+\delta)\le1-\log2\), and all other terms in the sum of \(f\) total at most \(y\). Hence
\[
 C\le2L+2/d+2.01/d^2+y<2L+2/d+24\delta<2a+bW ,
\]
since \(a\ge L+1/d\) and \(2.8(L-2)>24\). The boundary term vanishes at both \(k=0\) and \(k=2\). This finishes the classification. The linear gap for \(B>1\) and the finite number of smaller types at fixed \(d\) prove the uniform positive gap.
\end{proof}

\section{Sharpness and stability}\label{sec:sharp}

By \eqref{eq:lift} and Lemma~\ref{lem:gap} the line inequalities are strict. We verify their range and sharpness. The maximum density in a connected nonclique is bounded by \(r_A\), with equality exactly for rings of \(A\)'s, by Gentner, Heinrich, Jäger and Rautenbach \cite[Theorem~1]{GHJR}. Their clustering coefficient is \(d\rho/(d-1)\). The one exceptional order \(d+1\) cannot affect limits.

Join \(x\) copies of \(P\) and \(y\) of \(A\) cyclically by single links using each port once, with \(x+y\ge2\). All cyclic orders work, including the two-block cycle, which uses two distinct links at distinct ports. These graphs are simple and bridgeless and have no triangles across links. Put
\[
 p_P=2d,\quad p_A=d+1,\quad
 \gamma_P=d^2/(d-1)^2,\quad \gamma_A=p_A/(d-1),\qquad
 \mathcal R(x,y)=\gamma_P x+\gamma_A y .
\]
With \(Z=Z_{a_{PA},b_{PA}}\), the exact identities are
\begin{equation}\label{eq:ring}
 n=p_P x+p_A y,\qquad W_G=wy,\qquad Z(G)=\mathcal R(x,y).
\end{equation}
Indeed a tree omits one link or separates the two ports internally in one piece. Restoring the missing edge of type \(Y\) counts the separating two-forests, whose number divided by \(\tau(Y)\) is \(\gamma_Y-1\). The log of \(\mathcal R(x,y)\) is \(o(n)\), so varying vertex proportions gives the whole segment \(PA\). The pure \(A\) construction is Alon's \cite{Alon}.

For odd \(d\) start with two \(F\)'s joined by a bridge. Two operations on a bridge preserve regularity and introduce no crossing triangles. One inserts \(P\) or \(A\) between the ends via its ports. The other subdivides the bridge by one vertex and attaches \(d-2\) copies of \(F\) there by single edges. Denote this second addition by \(J\). Its order increment is
\[
 p_J=1+(d-2)(d+2)=d^2-3 .
\]
Since bridge links are forced in a tree, each addition \(X=P,A,J\) has increments in \((W,C)\) equal to \((p_X/d)(r_X,D_X)\), with \(p_P,p_A\) as above. Thus mixtures give both segments \(PJ,JA\). This proves Theorem~\ref{th:env}.

\begin{proposition}[Stability at fixed degree]\label{prop:stability}
Fix \(d\ge10^6\). Use \(PA\) in the bridgeless or even-degree problem, or \(PJ,JA\) in the unrestricted odd-degree problem. Along any sequence of such graphs with orders tending to infinity, for the chosen line and any terminal decompositions as in Section~2.1, \(a+b\rho-D\to0\) if and only if \(q=o(n)\) and the total order of nonsingletons outside its two zero-gap types is \(o(n)\).
\end{proposition}
\begin{proof}
Necessity follows by \eqref{eq:lift} and the lemma, including the one-piece alternative. For sufficiency, choose a tree of \(Q\). A triangle crossing pieces has either two or three external edges. They give a closed walk of length two (two distinct parallel occurrences) or three in the quotient. A quotient tree therefore misses at least one of these edges. Each of its \(q\) omitted edges lies in at most \(d\) triangles, so there are at most \(dq\) crossing triangles. Extend the internal forests of an arbitrary spanning tree to piece trees. Their union with \emph{all} external edges contains the given tree and has \(n-1+q\) edges. Hence
\[
 1\le\frac{\tau(G)}{\prod_X\tau(X)}
 \le\binom{n-1+q}{q}=\exp(o(n)).
\]
Here \(\log\binom{N}{q}\le q\log(eN/q)\) for \(q>0\). Exceptional pieces contribute \(o(n)\) in total gap, since each gap is \(O_d(s)\) by the degree bound and \(1\le\tau(X)\le2^{ds/2}\). Summing gives the assertion. In odd degree on a line through \(J\), summing \(k-2\) also gives \(f=(d-2)S_0+o(n)\) for \(f\) copies of \(F\) and \(S_0\) singletons. This explains the weight of \(J\) in the limiting density.
\end{proof}

\section{A finite-order switch without bridges}\label{sec:switch}

An order is admissible if \(nd\) is even. All assertions about large orders below fix \(d\). Even degree rules out bridges by the parity of a degree sum on a shore. This section therefore covers the unrestricted even-degree problem as well.

Let \(b=b_{PA}\) and \(Z=Z_{D_P,b}\). At order \(n\), denote by \((x_-,y_-)\) and \((x_+,y_+)\) the nonnegative integer solutions of \(p_P x+p_A y=n\) with least and greatest \(y\), respectively. Put \(\mathcal R_\pm=\mathcal R(x_\pm,y_\pm)\). Since \(g=\gcd(p_P,p_A)=\gcd(2,d+1)\) divides \(n\), for all sufficiently large admissible \(n\) these endpoints exist, are distinct and satisfy
\[
 0\le y_-<p_P/g,\qquad 0\le x_+<p_A/g .
\]
Indeed solve first for \(y\) modulo \(p_P/g\) and then for \(x\) modulo \(p_A/g\), using the least nonnegative representative in each case.

\begin{theorem}\label{th:switch}
There is \(\xi_d>0\) such that for every sufficiently large admissible \(n\), throughout \(|\sigma-b|\le\xi_d\), the bridgeless minimizers of \(T_\sigma\) are exactly the rings with the indicated counts. Every cyclic order is allowed.
\[
\begin{array}{c|ccc}
 &\sigma<\sigma_n&\sigma=\sigma_n&\sigma>\sigma_n\\ \hline
 (x,y)&(x_+,y_+)&\text{either endpoint}&(x_-,y_-).
\end{array}
\]
Here
\begin{equation}\label{eq:switch}
 \sigma_n=b-\frac{\log(\mathcal R_+/\mathcal R_-)}{w(y_+-y_-)}
 =b-\frac{d\log(2-2/d)}{r_A n}+O_d(n^{-2}).
\end{equation}
For every \(\sigma\ge0\), even outside this interval, each bridgeless minimizer satisfies
\[
 W_G\le wy_-\ \text{ if }\ \sigma>\sigma_n,\qquad
 W_G\ge wy_+\ \text{ if }\ \sigma<\sigma_n .
\]
Thus on one side the triangle count stays bounded at fixed \(d\). On the other its shortfall from the density upper bound, measured in triangles, stays bounded.
\end{theorem}

\subsection{Uniformly few exceptional vertices}\label{sec:bound}

First \(Z(G)\le C_d n\) for any bridgeless minimizer at any \(\sigma\ge0\). For \(\sigma\le b\) compare the equivalent objective
\[
 Z(G)\exp\big((b-\sigma)(r_A n/d-W_G)\big)
\]
with the plus ring. The exponent is nonnegative for all large graphs by the density bound and bounded above for that ring because \(x_+\) is bounded. For \(\sigma\ge b\) compare \(Z(G)\exp((\sigma-b)W_G)\) with a bridgeless triangle-free competitor with \(Z=O_d(n)\). We recall the seed argument of \cite[Section~4.1]{Tri}, also used below. For a large integer \(N\), take two cyclic shores of size \(N\) with edges from left \(i\) to right \(i+j\) for \(0\le j<d\). Offsets 1 and 2 form a spanning cycle. The diagonal edges at \(0,d,\ldots,(t-1)d\) form an induced matching if \(N\ge td\): their cyclic spacing is at least \(d\), including the wrap spacing \(N-(t-1)d\ge d\). Thus no selected left vertex is adjacent to a different selected right vertex. Remove them and join all their endpoints to a new vertex, preserving triangle-freeness and the old spanning cycle. With even \(d\), choose \(2t=d\) to obtain all sufficiently large odd orders, as well as the even orders from the original cyclic graphs. The new vertex is joined to at least two old vertices, so every new edge belongs to a cycle. With odd \(d\), choose \(2t=d-1\) and join the two deficient vertices of two such graphs by a bridge. This gives triangle-free bridged graphs at all sufficiently large even orders. For the bridgeless comparison use the original cyclic graphs and, in even degree, their one-vertex extensions. For the odd-degree unrestricted comparison use the bridged graphs. Choose one finite seed per admissible residue and repeatedly insert \(P\) along an edge, choosing a bridge in the bridged construction. The increment in \(Z\) is constant, as explained below.

A single piece is now excluded by the linear gap for \(k=0\). The quotient is bridgeless, since a bridge in it would be a bridge in the original graph. Write \(E_Q=|E(Q)|\), \(B_0\) for the total order of nonsingletons other than \(P,A\), and \(S_0\) for the singleton count. Each \(Q-e\) is connected of rank \(q-1\) and inherits the cut bound. Summing its tree count over the individual edge occurrences counts each tree of \(Q\) exactly \(q\) times, since it omits \(q\) edges. Thus
\begin{equation}\label{eq:bridge}
 Z(G)\ge (E_Q/q)\exp(\epsilon_d B_0+\zeta(q-1)),\qquad
 n\le p_P E_Q+B_0,\qquad (d-2)S_0\le2q-2 .
\end{equation}
The second bound uses \(q\ge1\), and the last uses the minimum quotient degree two. Consequently the exponential is at most \(C_d q(p_P+B_0)\). This bounds \(q,B_0,S_0\) independently of \(\sigma\).

\subsection{The extra cost of a nonring}

If every piece is \(P\) or \(A\), the connected two-regular quotient gives a ring, including the two-edge cycle. Otherwise consider the maximal nonempty strings of two-port pieces in the quotient, retaining edge occurrences. They are paths with endpoints in the residual pieces, possibly with both endpoints in the same piece or even at the same original vertex. Each string consumes two residual incidences, so there are at most \(d(B_0+S_0)/2\) strings. Retain the first actual block of each string from a chosen end. Keep all other vertices and the edges among them, and reconnect each retained string to its original two endpoint vertices. The resulting graph \(K\) has bounded order. In particular,
\[
 |V(K)|\le B_0+S_0+2d\cdot d(B_0+S_0)/2.
\]
The retained block has two distinct ports, so even a return to one vertex produces two different edges. Reversing a string or having two strings with the same endpoint pair poses no problem. The links are triangle-free since the ports within a block are nonadjacent and each has only one exterior incidence.

To recover the original graph, reinsert the omitted actual blocks in order on the current link of their string, using their original orientations. All residual edges and vertex labels outside the string stay fixed. At every stage the quotient has the same residual incidence pattern, with each string a path containing at least one block. Its rank and the exceptional vertex count are unchanged. The graph stays simple and regular. Every internal edge is on a cycle, and each exterior edge is on a cycle because an original quotient cycle through that string is still realized through the shorter path. Hence the whole history is bridgeless, and its last graph has exactly the original incidence occurrences. This common history will also allow us to delete the next marked link before pricing its reinsertion.

If \(e\) lies in no triangle, inserting one block of type \(Y=P,A\) in its place changes \(Z\) by
\begin{equation}\label{eq:insert}
 Z(G')-Z(G)=\gamma_Y Z(G-e).
\end{equation}
Indeed \(Z(Y)=1\), and triangle weights multiply because \(W_{G'}=W_G+W_Y\). Trees using \(e\) extend with an internal tree. For a tree of \(G-e\), one can omit either new link or use both with an internal separating two-forest. The latter alternatives contribute the factor \(2+(\gamma_Y-1)\) in units of the internal tree count. This proves \eqref{eq:insert}. Along one string, deleting the next current link leaves the most recently inserted block attached on one side only. Its internal normalized count is one, while that one link is a bridge. Thus the deletion value of that string is unchanged, including when the inserted type changes.

During reconstruction, let \(Y_0\) be any intermediate graph and \(e\) the next exterior link to be expanded. The quotient rank is still \(q\). After deleting \(e\), the quotient is connected of rank \(q-1\). It still has the cut property. In an induced subset of size at least two containing a string block isolate that block at a cost at most two. For subsets wholly in the residual quotient, all induced edges are unchanged from the original quotient, or deleted. This is where retaining one block of each string matters. Lift trees with the \emph{original} charges \(k=ds-2|E(X)|\), since none of the internal pieces changed on deleting the link. Their sum after subtracting two per piece is \(2q-2\) before deletion. The quotient tree lower bound for the deletion instead uses rank \(q-1\). Therefore
\[
 \log Z(Y_0-e)\ge\epsilon_d B_0+\eta(q-1)-2u(q-1)
 \ge\mu_d:=\min(\epsilon_d,\zeta)>0 .
\]
Indeed \(B_0=0,\ q=1\) would force \(S_0=0\) and a ring. Thus if \(x,y\) count the reinserted \(P,A\) blocks, respectively,
\[
 Z(G)\ge Z(K)+e^{\mu_d} \mathcal R(x,y),\qquad
 W_G=W_K+wy,\qquad p_P x+p_A y=n-|V(K)|.
\]

\begin{proof}[Proof of Theorem~\ref{th:switch}]
Choose a ring at order \(n\) with feasible \(y'\) nearest \(y\), and corresponding \(x'\). The spacing \(p_P/g\) and endpoint bounds give \(|y'-y|\le p_P/g\). The order of \(K\) is bounded, so \(\mathcal R(x',y')=\mathcal R(x,y)+O_d(1)\) and \(|wy'-W_G|\le K_d\) for a constant \(K_d\). Choose
\[
 0<\xi_d\le\min\{b/2,\mu_d/(2(K_d+1))\}.
\]
For \(|\sigma-b|\le\xi_d\) the ratio of the objective of this nonring to that of the ring is at least \(e^{\mu_d/2}\mathcal R(x,y)/\mathcal R(x',y')>1\) for all large \(n\), since \(\mathcal R(x,y)\) grows at least linearly. Thus only rings minimize there.

Set \(\alpha_P=\gamma_P/p_P=d/(2(d-1)^2)\) and \(\alpha_A=\gamma_A/p_A=1/(d-1)>\alpha_P\).
Up to an additive constant the log objective on rings is
\[
 \log\big(\alpha_P n+p_A(\alpha_A-\alpha_P)y\big)+(\sigma-b)wy .
\]
Strict concavity puts its minimum only at the two endpoints. Equating their values gives \eqref{eq:switch}, since \(\mathcal R_-=\alpha_P n+O_d(1)\), \(\mathcal R_+=\alpha_A n+O_d(1)\) and \(w(y_+-y_-)=r_A n/d+O_d(1)\). In particular the tie lies in the interval for all large \(n\).

Finally, compare any minimizer at \(\sigma>\sigma_n\) with the minus ring at both \(\sigma\) and \(\sigma_n\). At \(\sigma_n\) it cannot beat that ring. Subtracting the log values gives \((\sigma-\sigma_n)(W_G-wy_-)\le0\). The plus ring yields the other inequality.
\end{proof}

\paragraph{An exact family.}
Let \(n\) be a sufficiently large multiple of \(\operatorname{lcm}(p_P,p_A)\). Then the endpoints are the pure rings, and the second expression in \eqref{eq:switch} holds with zero error. At the tie, every genuine mixture loses strictly, even though every limiting density between the endpoints is sharp for the line \(PA\).

\paragraph{A window of width \(1/n\).}
Another way to see the jump is to set \(\sigma=b+cd/n\) for fixed real \(c\). Relative to the normalization at \(b\) the extra factor is \(e^{c\rho}\), of constant order. Theorem~\ref{th:switch} gives
\[
 \lim_{n\to\infty}\frac{1}{n}
 \min_{G\ {\rm bridgeless},\,|V(G)|=n} Z(G)e^{c\rho}
 =\min\{\alpha_P,\ \alpha_A e^{c r_A}\}
\]
along admissible orders. Indeed the two endpoint ring densities tend respectively to \(0,r_A\) and their normalized costs divided by \(n\) tend to \(\alpha_P,\alpha_A\). Thus the limiting change occurs at \(c=-\log(2-2/d)/r_A\), which is negative because the bipartite block has the smaller cost per vertex at the tie of the exponential rates.

\subsection{A finite list on each side}

Define the normalized objective at a vertex \(X=P,A,J\) by
\[
 Z_X^\sigma(G)=T_\sigma(G)\exp\big((D_X-\sigma r_X)n/d-nL\big).
\]
This equals the common line normalization at a slope incident to \(X\).
\begin{corollary}\label{cor:list}
On the side \(\sigma\ge\sigma_n\) use \(X=P\), and on \(0\le\sigma\le\sigma_n\) use \(X=A\). In each admissible residue modulo \(p_X\), for all sufficiently large \(n\), the bridgeless minimum of \(Z_X^\sigma\) is the least of a fixed finite list
\[
  (a_i n+c_i)\exp((\sigma-b)h_i),\qquad a_i>0 .
\]
Each row, with core \(K\), is eligible only when \(n-|V(K)|\) is a nonnegative multiple of \(p_X\). The starting order works simultaneously over the indicated side.
\end{corollary}
\begin{proof}
At the tie use the appropriate endpoint ring for the chosen side. The finite lists need an attaining graph for each side at equality. Every minimizer on a strict side has the corresponding bounded reduction. On the \(P\) side the bound on \(W_G\) bounds the number of \(A\)'s in the split. On the \(A\) side the bounded shortfall \(r_A n/d-W_G\) bounds the number of \(P\)'s. Indeed the vertices outside \(P,A\) have bounded total order by \eqref{eq:bridge}, and at most \(dq\) triangles cross pieces. Thus each additional \(P\) contributes \(r_A p_P/d>0\) to the shortfall up to a bounded total error.

Shorten only strings of \(X\), treating every other piece as residual. The same occurrence-preserving construction leaves a bounded graph \(K\) with one marked link per nonempty string. If all pieces have type \(X\), designate one actual block as residual before extracting the remaining string. This covers pure rings without an empty core. All marks are distinct and triangle-free, and the inverse sequence replaces the current mark by the next link of that same string.

At any mark \(e\), the first increment of \(Z\) is \(\gamma_X Z(K-e)>0\), since \(K\) is bridgeless. Insertions at other marks can only increase this price, by applying \eqref{eq:insert} after deleting \(e\), with disconnected counts zero. For example, an insertion at another mark \(f\) raises the price at \(e\) by \(\gamma_X^2 Z(K-\{e,f\})\). After deletion, an insertion in a disconnected component cannot join distinct components, so the same identity is valid with value zero. Further insertions at the same mark retain its price along that string. By induction through the common expansion history, every actual allocation of \(t=(n-|V(K)|)/p_X\) blocks costs at least
\[
 Z(K)+t\gamma_X\min_e Z(K-e).
\]
Putting all \(t\) blocks at a cheapest mark attains this bound and remains feasible. The triangle weight is independent of their allocation.

For \(X=P,A\), the identity \(D_X=D_P+b r_X\) gives
\[
 Z_X^\sigma(G)=Z(G)e^{(\sigma-b)(W_G-r_X n/d)}.
\]
Because \(W_G=W_K+t p_X r_X/d\), the exponent coefficient is the constant \(h_i=W_K-r_X|V(K)|/d\). The affine factor has slope \(a_i=\gamma_X\min_e Z(K-e)/p_X>0\) and intercept \(c_i=Z(K)-a_i|V(K)|\). There are only finitely many marked graphs up to relabeling, since the residual order and the number of strings are uniformly bounded. For each flag and residue, list their affine-exponential costs, with a row eligible precisely if \(n-|V(K)|\) is a nonnegative multiple of \(p_X\). At all sufficiently large orders every row of the corresponding residue is eligible. Each expansion is feasible, and the shortening of an attaining graph gives a row whose cost cannot be larger than that minimum. This proves the corollary.
\end{proof}

\section{Odd degree when bridges are allowed}\label{sec:odd}

Let \(d\) be odd. The vertex giving the largest \(D_X-\sigma r_X\) changes at \(b_{JA}\) and \(b_{PJ}\). Use the closed intervals
\[
 I_A=[0,b_{JA}],\qquad I_J=[b_{JA},b_{PJ}],\qquad I_P=[b_{PJ},\infty).
\]
Either normalization applies at a shared endpoint.

\begin{theorem}\label{th:odd}
For \(X=A,J,P\), in each even residue modulo \(p_X\), for all sufficiently large even \(n\), the unrestricted minimum of \(Z_X^\sigma\) is the least of a fixed finite list
\[
 \exp(c_i+h_i\sigma),\qquad \sigma\in I_X.
\]
One starting order works for all \(\sigma\ge0\). Every minimizer then has a bridge.

On \(I_J\) put \(a=D_J-\sigma r_J,\ u=(L-a/d)/(d-2)\) and \(n_0=2(d+2)\). Uniformly on this interval the minimum is at least \(e^{2u}\) for all sufficiently large even \(n\). For fixed \(\sigma\), the table gives the least eventual positive even period of the minimum of \(Z_J^\sigma\) and the large orders attaining equality.
\begin{center}\normalfont
\begin{tabular}{@{}lll@{}}
\toprule
Penalty & Period & Orders attaining \(e^{2u}\)\\
\midrule
\(b_{JA}\) & \(2\) & Every even order\\
\(b_{JA}<\sigma<b_{PJ}\) & \(d^2-3\) & \(n\equiv n_0\pmod{d^2-3}\)\\
\(b_{PJ}\), \(3\nmid d\) & \(2\) & Every even order\\
\(b_{PJ}\), \(3\mid d\) & \(6\) & \(n\equiv4\pmod 6\)\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\subsection{A bounded comparison}

Any bridge can receive one of the three additions in Section~\ref{sec:sharp}. Adding \(Y\) changes \(\log Z_X^\sigma\) by
\begin{equation}\label{eq:price}
 \frac{p_Y}{d}\big((D_X-\sigma r_X)-(D_Y-\sigma r_Y)\big).
\end{equation}
This is nonnegative on \(I_X\) and zero for \(Y=X\). For \(X=A,J\), start with the two \(F\)'s joined by a bridge. By adding \(P,A\) one obtains all sufficiently large even orders, since \(\gcd(p_P,p_A)=2\). Choose one example per even residue modulo \(p_X\) and repeat the addition \(X\). On the compact interval \(I_X\) their normalized counts are bounded uniformly. For \(X=P\) use the triangle-free seed with a bridge in each even residue constructed in Section~\ref{sec:bound}. Its normalized value is independent of \(\sigma\) and the \(P\) addition preserves it. Hence all the minima in the theorem are bounded above by a common constant \(C_d\).

For any minimizing graph of large order, its normalized value at \emph{one of the two critical slopes} is also at most \(C_d\). On \(I_A\) use \(W_G\le r_A n/d\) to move to \(b_{JA}\), and on \(I_P\) use \(W_G\ge0\) to move to \(b_{PJ}\). On \(I_J\) the log value is affine, so at least one endpoint works.

\subsection{Discarding repeated pieces}

Split the graph and use that endpoint in \eqref{eq:lift}. There is more than one piece at large orders. The rank \(q\) and the total order outside singletons, \(F,P,A\) are bounded by \eqref{eq:lift} and Lemma~\ref{lem:gap}. The first inequality of \eqref{eq:lift} also bounds \(\tau(Q)\).

Fix one tree of \(Q\). For each of its nonbridge edges an exchange with some edge outside the tree gives a different tree, distinguished by the edge removed. Hence \(Q\) has at most \(q+\tau(Q)-1\) nonbridge edges. The terminal nonsingletons are internally bridgeless. Bridges of \(G\) therefore correspond exactly to bridges of \(Q\).

Delete all bridges of \(G\). Retain intact every resulting component that contains a piece outside the four listed types or contains a nonbridge edge of \(Q\). Let \(M\) bound both the total exceptional order and the number of nonbridge quotient edges. Except for an isolated exceptional piece, each constituent piece touches one of those edges. Since each of the four listed types has at most \(2d\) vertices and each edge touches two pieces, the order of the retained components is at most
\[
 B_{\mathrm{ret}}=(1+4d)M .
\]
In particular the original graph must have a bridge once \(n>B_{\mathrm{ret}}\). The other components are single pieces, called free here, of types singleton, \(F,P,A\), with bridge degrees \(d,1,2,2\).

The components after bridge deletion form a tree when contracted. We may reconnect them by \emph{any} tree with their prescribed degrees, matching its incidences to the available ends in each component. This keeps the graph simple since the neighbors in the component tree are distinct, even when several ends are at the same vertex. Every new link is a bridge. Tree counts multiply and triangle counts add.

This freedom lets us remove groups of free pieces that need not have been adjacent. A free \(P\) or \(A\) has bridge degree minus two equal to zero. A group of one free singleton and \(d-2\) free \(F\)'s also has total degree minus twice its size equal to zero. It has exactly the order, triangle and cost increments of \(J\). After removing any such groups the remaining component degrees still sum to twice the number of components minus two. All these degrees are positive because the original contracted bridge tree had at least two vertices. The balance rules out zero remaining components (which would have sum \(-2\)) and one remaining component (which would require degree zero). A new tree exists by the Prüfer code with each component label appearing its degree minus one times. Attach its edges bijectively to the original free ends of each retained occurrence. The new graph has exactly the union of the retained component vertices, the retained internal tree-count product, and their triangle sum. Its order is the original order less the removed group sizes.

For each type of addition \(Y=P,A,J\), remove free groups in batches of \(p_X/\gcd(p_X,p_Y)\) as long as possible. Each removal preserves order modulo \(p_X\) and cannot increase \(Z_X^\sigma\) by \eqref{eq:price}. The numbers of free \(P,A\) and complete \(J\) groups left are bounded. To see that the remaining singletons and \(F\)'s are bounded too, write their numbers as \(s_0,f_0\). If the retained components have bridge degrees \(k_i\), the tree identity gives
\[
 f_0=2+(d-2)s_0+\sum_{\rm retained}(k_i-2).
\]
The absolute value of the sum is at most \((d+2)B_{\mathrm{ret}}\), since at most \(B_{\mathrm{ret}}\) vertices belong to the retained components, each with at most \(d\) available ends. Also \(\min(s_0,\lfloor f_0/(d-2)\rfloor)\) is bounded by the batch modulus. If the minimum is \(s_0\), the displayed identity bounds \(f_0\). Otherwise the bound on \(f_0\) and the same identity bound \(s_0\). All those bounds depend only on \(d\) and the selected residue modulus, independently of \(\sigma\).

The reduced graph still has a bridge. For each residue take all such bounded simple regular bridged graphs. The bounds used to retain components and free groups are independent of the penalty, and one maximum over the three finite collections gives a common threshold. Appending \(X\) on a bridge restores any sufficiently large order in the residue at exactly the reduced normalized value. Conversely reduction from a minimizer never increases its value. Thus the minimum over these finitely many graphs is exact, with each graph providing one affine function of \(\sigma\) in the logarithm. This proves the first part of Theorem~\ref{th:odd}.

\subsection{Exact periods}

On \(I_J\) the gap at every piece is the affine interpolation of its values for \(JA,PJ\), including the charge \(u\). The bound \(\eta>2u\) persists. All large-order minimizers have a nontrivial quotient. By \eqref{eq:lift}, equality at \(e^{2u}\) requires \(q=0\) and all pieces tight. Conversely a tree of tight pieces attains equality since all links are bridges. In the interior, only singletons and \(F\)'s qualify. At \(b_{JY}\) or \(b_{YJ}\) the two-port type \(Y\) qualifies as well.

With \(s_0\) singletons there must be \(2+(d-2)s_0\) copies of \(F\). The equality orders are therefore exactly
\[
 n=n_0+s_0 p_J+j p_Y,\qquad s_0,j\ge0 ,
\]
where the last summand is absent in the interior. Every such order is realized by the additions starting from the two \(F\)'s. At an endpoint these are eventually all orders in the indicated residue modulo \(\gcd(p_J,p_Y)\), by solving the congruence for a bounded nonnegative \(j\). At that slope both \(p_J\) and \(p_Y\) are eventual periods of the minimum by the first part. Their greatest common divisor is also an eventual period, by repeated subtraction on the tail. Since
\[
 \gcd(d^2-3,d+1)=2,\qquad \gcd(d^2-3,2d)=2\gcd(3,d)
\]
for odd \(d\), we obtain the table. For example, \(d=1{,}000{,}005\) gives \(3\mid d\). At \(b_{PJ}\) every added \(P\) or \(J\) has order divisible by six, while the two initial leaves have order \(2{,}000{,}014\equiv4\pmod6\). At sufficiently large orders the other two even residues have strictly greater normalized cost. The periods are least because any eventual period must preserve the single residue of equality. This completes the proof.

\section{A direct check of the density endpoint}

For completeness we give the large-degree case of the density bound of \cite[Theorem~1]{GHJR}, together with a quantitative estimate for the vertices outside the extremal blocks.
\begin{proposition}[Density and coverage]\label{prop:density}
Let \(G\) be finite, connected, simple, and \(d\)-regular with \(d\ge7\) and \(G\ne K_{d+1}\). Let \(x\) be the fraction of vertices in the union of closed neighborhoods inducing a copy of \(A=K_{d+1}-e\). Then
\[
 \frac{12(1-x)}{d^2(d+1)}\le r_A-\rho\le r_A(1-x).
\]
In particular \(\rho=r_A\) holds exactly for rings of \(A\)'s, and at fixed \(d\), \(\rho\to r_A\) if and only if \(x\to1\).
\end{proposition}
\begin{proof}
Write \(h_v\) for the number of missing pairs in the open neighborhood of \(v\). Then
\[
 h_v\ge1,\qquad
 \rho=1-\frac1d-\frac{2}{nd^2}\sum_v h_v .
\]
Indeed \(h_v=0\) would give a clique component, and each triangle is counted at three vertices.

For each vertex with \(h=h_v\le2\), its closed neighborhood \(S\) induces a clique missing \(h\) edges. There are \(c\ge d+1-2h\) vertices meeting no missing edge in \(S\). Each has closed neighborhood \(S\) and defect \(h\). A vertex with \(j\ge1\) missing incidences has \(j\) outside neighbors missing all \(c\) fully adjacent vertices and so has defect at least \(jc>2\). Thus two different such blocks have disjoint sets of fully adjacent vertices. Any shared vertex would be deficient in both blocks, hence adjacent to both sets, impossible since \(2(d-3)>d\).

Summing this \(jc\) bound over the vertices with missing incidences, and adding \(hc\) from the others, gives total defect at least \(3hc\) per block. For \(h=1\) this is exactly \(3(d-1)\), since each of the two ports has defect \(d-1\). For \(h=2\) the lower bound is at least \(6(d-3)\ge3(d+1)\). Every uncovered vertex has defect at least three.

Let \(x\) be the fraction of vertices in the \(h=1\) blocks. By this defect estimate on one side and counting just the triangles in those copies of \(A\) on the other,
\[
 \frac{12(1-x)}{d^2(d+1)}\le r_A-\rho\le r_A(1-x).
\]
The inequalities give the limiting equivalence and force complete coverage at equality. Connectivity and regularity then give a ring, and the exact block counts in \eqref{eq:ring} show every such ring attains equality.
\end{proof}

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The switch locates the two competing ring compositions in a neighborhood whose width may depend on \(d\). The finite lists do not give a practical starting order or enumerate all cores. The limiting boundary prescribes a limiting density. It does not solve exact minimization at every prescribed integer pair \((n,H)\). Finding effective onset bounds and identifying the exceptional odd residue constants remain open in this work.

\paragraph{Research standard, status and verification.}
The author uses his own published research and verification protocol, the AI Assisted Mathematical Research Public Release Standard (AIM-R), version 2.6 \cite{AIM}. The proved results are established by its Section 2 formal-verification route. The 423 integrated Lean modules were rebuilt from source in guarded stages across two machines. A five-theorem adapter verifies Corollary~\ref{cor:list}'s active-vertex normalization; a further checked two-theorem supplement pins its exact switch. Theorem~\ref{th:switch}'s full table and window limit follow by composition of the checked statements, detailed in the theorem map. The exact portions of the cut, spectral and seed dependencies cited from \cite{Deg,Tri} are formally checked and included in the support. The map also identifies the different formal and written proof routes for quotient counting, triangle-free competitors and bridge-tree construction. The organization and readability guide \cite{Guide} applies.

\paragraph{AI assistance and actual human assessment.}
The author chose the direction and retains responsibility for release and corrections. Astra and GPT contributed the triangle-sensitive approach, boundary and stability arguments, Lean proof development and finite-order reductions. Claude contributed the density and synchronized-contraction proofs, and Meta developed the F-block calculation, bridge addition and near-bipartite comparison. Codex developed the cutoff transfer, completed the graph-level and formal arguments, checked the proofs and prepared the exposition. Claude Opus 5.6 (Anthropic) provided final-cycle adversarial AI review of private Revision 3, reconstructed its mathematical arguments and reported an unsegmented Linux replay of its integrated Lean proofs with all 423 project objects and 1,318 reports matching. It also supplied the exact-switch supplement, which was subsequently replayed by Codex. The review was in a fresh context, with two earlier proof contributions from the same model family. The corrections from that review are included in this edition. GPT-6.2 (OpenAI) provided fresh-context blind adversarial AI review of the preceding Version 1 candidate, reconstructed its mathematical arguments and checked formal interfaces and static support. Its minor documentation and exposition findings are addressed here. It did not execute Lean. No qualified human mathematical examination is documented.

\paragraph{Tools and computational resources.}
Python rational arithmetic and exact integer determinants on a CPU tested margins and examples. Lean 4.19.0 (commit 6caaee842e94) with pinned Mathlib checks the formal proofs. The transitive-axiom reports use only propositional extensionality, classical choice and quotient soundness. The archived replay uses the pinned external compiler and library, and a portable integrated mode compares declaration types and axioms. The support report records the actual author-side executions and the independent review scopes. The final editorial preparation preserves the checked proof inputs and carries their replay evidence forward.

\paragraph{Reproducibility and supporting material.}
The exact Version 1 record is identified by DOI \nolinkurl{10.5281/zenodo.25578076}. Its companion support ZIP contains the \href{https://doi.org/10.5281/zenodo.25578076}{Theorem and hypothesis map} (\nolinkurl{THEOREM-AUDIT.md}) and \href{https://doi.org/10.5281/zenodo.25578076}{Lean rebuild instructions} (\nolinkurl{README.md}). It also contains the verification report (\nolinkurl{VERIFICATION-REPORT.md}), the exact source archives, dependency pins and replay receipts.

\paragraph{Reuse and declarations.}
Original material is dedicated under CC0 1.0. The included companion manuscripts retain their original claim status. Third-party materials and dependencies retain their upstream rights and licenses.

\paragraph{Comments and Corrections.}
Comments, questions and suggested corrections are welcome at \url{https://tally.so/r/XxVr7O}. Please identify the edition and affected statement. Released versions will be preserved and substantive corrections linked to the relevant edition.

\end{document}